\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}\usepackage[expansion=false]{microtype}
\usepackage{url}
\usepackage[hidelinks,
 pdftitle={A binomial soundness bound for a six-bit permutation check},
 pdfauthor={Yutong Zhang and Yaoran Yang}]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\sg}{\operatorname{Succ}}
\newcommand{\co}{\preccurlyeq}
\newcommand{\gco}{\succcurlyeq}
\newcommand{\pcert}{p_{\mathrm{cert}}}
\title[A binomial soundness bound]{A binomial soundness bound for a six-bit permutation check}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{}

\begin{document}
\begin{abstract}
Carozza, Couteau, and Joux use a single permutation to check
share conversion across $w$ blocks in their MPC-in-the-head argument.
For blocks of length six, fix any preprocessing pair and any
$f$-strongly invalid candidate witness whose blocks have odd Hamming
weight. We prove that the check accepts with probability at most
$\binom wf^{-1}$ over a uniform permutation of the $6w$ coordinates.
This is the bound in Conjecture~8 of the full version of their
paper. The proof accounts for the dependence between blocks by
counting accepted words of each composition.
\end{abstract}
\maketitle

\section{The share conversion check}
Carozza, Couteau, and Joux use a permutation challenge to check the
conversion of binary shares to shares modulo three in their
MPC-in-the-head argument for regular syndrome decoding
\cite[Defs.~4--5, pp.~14--16, and \S6.1, pp.~19--20]{full}.
For blocks of length $T=6$, Conjecture~8 of the full version asks
whether the combinatorial term in the soundness error can be taken
to be at most $\binom wf^{-1}$. The conference paper
\cite[pp.~546--548, 558]{conf} conjectures where a counting
estimate attains its optimum. We bound the probability in Definition~5
directly.

Fix integers $w\ge1$, $K=6w$ and $0\le f\le w$.
For a candidate witness $x\in\F_2^K$, let $x^j$ denote its $j$th
consecutive six-bit block. Assume that the Hamming weight $\wt(x^j)$
is odd for every $j$. Let $a,b,c$ count the blocks of weights $1,3,5$,
respectively, so $a+b+c=w$. A regular vector has weight one in each
block. Its complement, an antiregular vector, has weight five in each
block. The minimum numbers of blocks that must be changed to obtain
a regular or an antiregular vector are therefore $w-a$ and $w-c$,
respectively. On this domain, $x$ is $f$-strongly invalid exactly when
\begin{equation}\label{eq:distance}
             w-a>f,\qquad w-c>f.
\end{equation}

Fix an arbitrary preprocessing pair $(s,t)\in\F_2^K\times\F_3^K$.
The verifier samples a uniform permutation $\pi$ of all $K$ coordinates,
using $(\pi u)_i=u_{\pi(i)}$ for both vectors. For $1\le i\le K$, put
\[
 z_i=x_i\oplus s_{\pi(i)},\qquad
 x'_i=t_{\pi(i)}+z_i(1-2t_{\pi(i)})\quad\text{in }\F_3.
\]
We perform XOR in $\F_2$ and lift the resulting bit to $0$ or $1$
in $\F_3$. The acceptance event $\sg(x')$ requires
$\sum_{i=6j-5}^{6j}x'_i=1$ in $\F_3$ for every $1\le j\le w$.

\begin{theorem}\label{th:main}
For a candidate witness $x$ with odd block weights, put
\[
 d=\min\{\lfloor w/2\rfloor,w-a,w-c\}.
\]
For every fixed preprocessing pair $(s,t)$,
\begin{equation}\label{eq:main}
 \Pr_{\pi}[\sg(x')]\ \le\
  \left(\max_{a\le j\le w-c}\binom wj\right)^{-1}
  =\binom wd^{-1},
\end{equation}
where $j$ ranges over integers. If \eqref{eq:distance} holds, then
\begin{equation}\label{eq:uniform}
 \Pr_{\pi}[\sg(x')]\le
 \binom{w}{\min\{f+1,\lfloor w/2\rfloor\}}^{-1}\le\binom wf^{-1}.
\end{equation}
\end{theorem}

\section{Counting accepted permutations}
Set $r_i=(-1)^{s_i}(1-2t_i)\in\F_3$, reading bits in exponents as
integers. Since $1-2z_i=(-1)^{x_i}(-1)^{s_{\pi(i)}}$ in $\F_3$,
\[
  1-2x'_i=(1-2z_i)(1-2t_{\pi(i)})=(-1)^{x_i}r_{\pi(i)}.
\]
In $\F_3$ we have $6=0$ and $-2=1$. Thus for every block $j$,
\[
 \sum_{i=6j-5}^{6j}(-1)^{x_i}r_{\pi(i)}
   =6-2\sum_{i=6j-5}^{6j}x'_i
   =\sum_{i=6j-5}^{6j}x'_i.
\]
The block passes exactly when its signed sum is one.

Use variables $(X_0,X_1,X_2)=(X,Y,Z)$. For $h\in\{1,3,5\}$ define
\begin{equation}\label{eq:polys}
 P_h=\sum_{\substack{v\in\F_3^6\\
  \sum_{i>h}v_i-\sum_{i\le h}v_i=1}}\prod_{i=1}^6X_{v_i},
 \qquad S=(X+Y+Z)^6.
\end{equation}
Write $A=P_1$, $B=P_3$ and $C=P_5$. Only the constraint in the sum
uses field arithmetic. All coefficients are integers. Permuting
coordinates within a block moves its minus signs to the first $h$
positions without changing its monomial.

For a triple $m=(m_0,m_1,m_2)$ of nonnegative integers, let $[m]$
extract the coefficient of $X^{m_0}Y^{m_1}Z^{m_2}$ and put
$|m|=m_0+m_1+m_2$. Take $m$ to be the composition of $r$, so $m_i$
counts its entries equal to $i$. Every word of composition $m$ arises
from exactly $\prod_{i=0}^2m_i!$ permutations of $r$. The product
$A^aB^bC^c$ counts concatenations of accepted blocks in the fixed
block order of $x$. Extracting a single coefficient enforces the
composition across all blocks. Hence
\begin{equation}\label{eq:ratio}
 \Pr_{\pi}[\sg(x')]=\frac{[m]A^aB^bC^c}{[m]S^w},\qquad
 [m]S^w=\frac{(6w)!}{m_0!m_1!m_2!}>0.
\end{equation}

Write $D\co E$ when $E-D$ has nonnegative coefficients. Addition
and multiplication by polynomials with nonnegative coefficients
preserve this order. For fixed signs the targets $1$ and $2$ are
disjoint. Negating the signs turns target $2$ into target $1$ and
changes the number of minus signs from $h$ to $6-h$. Reordering the
coordinates gives $P_h+P_{6-h}\co S$, whence
\begin{equation}\label{eq:easy}
                        A+C\co S,\qquad 2B\co S.
\end{equation}
The coefficient of $X^5Y$ is $5+3=8$ in $A+B$ and $6$ in $S$.
Thus $A+B\not\co S$.

\section{Powers of the block enumerators}
\begin{lemma}\label{lem:powers}
For $P=A+B$ or $P=C+B$ and every integer $n\ge2$, one has $P^n\co S^n$.
\end{lemma}
\begin{proof}
Negating each letter interchanges $Y$ and $Z$. It also negates the
signed sum, so the sign reversal above interchanges $A$ and $C$ and
fixes $B$. It suffices to treat $P=A+B$. Put
\[
 \begin{aligned}
   U&=X+Z, & Q&=X^4+Z^4,\\
   R&=U^2-2UY+12Y^2, & E&=S-P-QR.
 \end{aligned}
\]
The product $QR$ matches the coefficients $1,-2,12$ of
$Z^6,YZ^5,Y^2Z^4$ in $S-P$ and their counterparts with $X$ and $Z$
interchanged. To prove $0\co E$, observe that $v_i\mapsto 2-v_i$
interchanges $X$ and $Z$. For $h=1$ the signed sum $\sigma$ becomes
$8-\sigma$, which preserves target $1$ in $\F_3$. For $h=3$ it becomes
$-\sigma$, and swapping the two triples restores $\sigma$. Thus $P$ and $E$
are symmetric in $X$ and $Z$.

For $|m|=6$, put $N_m=6!/\prod_{i=0}^2m_i!$ and let $q\in\{0,1,2\}$
be the residue of $1-m_1-2m_2$ modulo three. If $u_i$ copies of letter
$i$ occupy the $h$ negative positions, the signed sum is
$m_1+2m_2-2(u_1+2u_2)$ in $\F_3$. Thus the block passes exactly when
$u_1+2u_2\equiv q\pmod 3$.

Label the six copies and permute them uniformly. Each word of
composition $m$ has $\prod_{i=0}^2m_i!$ such labelings. The negative
positions are fixed. Each $h$-subset of copies fills those positions in
$h!(6-h)!$ permutations. Counting the subsets by $u$ gives
\begin{equation}\label{eq:local}
 [m]P_h=\frac{N_m}{\binom6h}
 \sum_{\substack{0\le u_i\le m_i,\ |u|=h\\u_1+2u_2\equiv q\pmod 3}}
                  \prod_{i=0}^2\binom{m_i}{u_i}.
\end{equation}
In particular $[m]A=N_m m_q/6$. Using \eqref{eq:local} for $h=1,3$
and subtracting $QR$ from $S-P$ gives the following coefficients.
Row $j$ lists the coefficients of $X^iY^jZ^{6-j-i}$ in order of
increasing $i$ from $0$ to $\lfloor(6-j)/2\rfloor$. Symmetry supplies
the rest.
\begin{center}
\small
\begin{tabular}{c@{\qquad}l@{\qquad}l@{\qquad}l}
\toprule
$j$ & $S$ & $P$ & $E$\\\midrule
0 & $1,6,15,20$ & $0,4,13,9$ & $0,0,1,11$\\
1 & $6,30,60$ & $8,14,41$ & $0,18,19$\\
2 & $15,60,90$ & $3,51,57$ & $0,9,33$\\
3 & $20,60$ & $19,31$ & $1,29$\\
4 & $15,30$ & $8,29$ & $7,1$\\
5 & $6$ & $3$ & $3$\\
6 & $1$ & $1$ & $0$\\\bottomrule
\end{tabular}
\end{center}
Every entry in the last column is nonnegative. To handle the negative
term in $R$, take $H=S$ or $H=S+P$ and write $H_j=[Y^j]H$, with
$H_j=0$ outside $0\le j\le6$. Use the same convention for $S_j$.
Since $P$ has nonnegative coefficients,
$S_j\co H_j$ for every $j$. The table gives
\[
 S_j=\binom6j U^{6-j}\quad(0\le j\le6),\qquad
 H_j\co 2S_j\quad(j\ne1).
\]
Also $H_1\co14U^5$, and $18U^4\co H_2$ when $H=S+P$.
For $0\le j\le8$ we have
\[
 [Y^j](RH)=U^2H_j-2UH_{j-1}+12H_{j-2}\gco b_jU^{8-j}.
\]
Indeed, for $j\ne2$ we use the lower bounds for $H_j,H_{j-2}$ and
the upper bound for $H_{j-1}$. This gives
\[
 b_j=\binom6j-4\binom6{j-1}+12\binom6{j-2},
\]
with out-of-range binomial coefficients set to zero. For $j=2$ the
two lower bounds in units of $U^6$ are $15-12+12$ for $H=S$ and
$18-28+12$ for $H=S+P$. Taking $b_2=2$ gives
\[
 (b_j)_{j=0}^8=(1,2,2,32,115,186,157,68,12).
\]
Thus $RH\gco0$ and $(S-P)H=EH+Q(RH)\gco0$ in both cases.
For $H=S$ this gives $SP\co S^2$, and for $H=S+P$ it gives
$P^2\co S^2$. Induction on $n\ge3$ now follows from
\[
 S^n-P^n=P(S^{n-1}-P^{n-1})+S^{n-2}(S^2-SP).\qedhere
\]
\end{proof}

\section{The binomial bound}
\begin{lemma}\label{lem:pascal}
Let $a,b,c$ be nonnegative integers with $a+b+c=w$.
For every integer $j$ satisfying $a\le j\le w-c$,
\begin{equation}\label{eq:pascal}
                    \binom wj A^aB^bC^c\co S^w.
\end{equation}
\end{lemma}
\begin{proof}
We induct on $w$. For $w=0$ both sides equal one. For $w=1$
the claim follows from \eqref{eq:easy}. Assume $w\ge2$.

First take $c=0$. If $a\ge w/2$, then $j\ge a$ and
$\binom wj\le\binom wa$. The binomial expansion and
Lemma~\ref{lem:powers} give
\[
  \binom wj A^aB^{w-a}\co \binom wa A^aB^{w-a}
  \co (A+B)^w\co S^w.
\]
If $a<w/2$, take the central term of $(A+B)^{2a}$ and multiply
by $(2B)^{w-2a}$. By \eqref{eq:easy} and Lemma~\ref{lem:powers},
\[
 \binom{2a}a 2^{w-2a} A^a B^{w-a}
       \co (A+B)^{2a}(2B)^{w-2a}\co S^w.
\]
When $a=0$, $(A+B)^0=1$. Put $M_n=\max_{0\le i\le n}\binom ni$.
Pascal's identity gives $M_{n+1}\le2M_n$, so
\[
 \binom wj\le M_w\le 2^{w-2a} M_{2a}=2^{w-2a}\binom{2a}a.
\]
For $a=0$ and arbitrary $c$, interchange $Y$ and $Z$. The triple
$(c,b,0)$ admits $w-j$ since $c\le w-j\le w$, and $\binom{w}{w-j}=\binom wj$.

Now suppose $ac>0$. The triples $(a-1,b,c)$ and $(a,b,c-1)$
admit the indices $j-1$ and $j$, respectively, since
\[
   a-1\le j-1\le (w-1)-c,\qquad
   a\le j\le (w-1)-(c-1).
\]
Multiply the two induction bounds by $A$ and $C$, respectively,
and add. By Pascal's identity and \eqref{eq:easy},
\[
  \binom wj A^aB^bC^c
  =\left(\binom{w-1}{j-1}+\binom{w-1}j\right)A^aB^bC^c
     \co (A+C)S^{w-1}\co S^w.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Extract $[m]$ in \eqref{eq:pascal} for the composition of $r$ and
divide by $[m]S^w>0$ in \eqref{eq:ratio}. This gives
$\binom wj\Pr_\pi[\sg(x')]\le1$ for every $a\le j\le w-c$.

The interval is nonempty since $w-c=a+b$. If $a>\lceil w/2\rceil$,
the maximum occurs at $a$ and equals $\binom{w}{w-a}$.
If $w-c<\lfloor w/2\rfloor$, it occurs at $w-c$ and equals $\binom{w}{w-c}$.
Otherwise the interval contains a central index and the maximum is
$\binom{w}{\lfloor w/2\rfloor}$. In each case this is $\binom wd$,
proving \eqref{eq:main}. Under \eqref{eq:distance} both $w-a$ and $w-c$
are at least $f+1$. Consequently
\[
 \lfloor w/2\rfloor\ge d
 \ge\min\{f+1,\lfloor w/2\rfloor\}\ge\min\{f,w-f\}.
\]
Symmetry and monotonicity of $\binom wi$ up to the middle give
\eqref{eq:uniform}, including the case $f>w/2$.
\end{proof}

\section{The combinatorial bound in the soundness error}
Definition~5 of \cite{full} requires a single $p\in(0,1)$ for all
admissible $x$ and all preprocessing pairs $(s,t)$. Set
\[
 \pcert(6w,w,f)=
 \begin{cases}
 \displaystyle\binom{w}{\min\{f+1,\lfloor w/2\rfloor\}}^{-1}
     & \text{if }w\ge2\text{ and } f<w,\\[6pt]
 1/2 & \text{if }w=1\text{ or }f=w.
 \end{cases}
\]
In the first case the lower index lies between $1$ and $w-1$, so
$\pcert\in(0,1)$ and \eqref{eq:uniform} applies. When $w=1$ and $f=0$,
only weight three is admissible, and \eqref{eq:ratio} and $2B\co S$
give the bound $1/2$. For $f=w$, \eqref{eq:distance} is
impossible.
\par\medskip\begin{samepage}\noindent
In all cases, every admissible triple $(x,s,t)$ satisfies
\[
 \Pr_\pi[\sg(x')]\le\pcert(6w,w,f)\le\binom wf^{-1}.
\]
This choice of $\pcert$ proves the displayed inequality in Conjecture~8
of \cite[p.~20]{full}.\par\end{samepage}

With non-strict thresholds $w-a,w-c\ge f$, \eqref{eq:main} would
instead give the probability bound
$\binom{w}{\min\{f,\lfloor w/2\rfloor\}}^{-1}$. This expression can
equal one, whereas Definition~5 requires $p<1$.

For $n\ge1$ virtual parties, the soundness bound in
\cite[Thm.~6, p.~16]{full} is $1/n+(1-1/n)p$, which is nondecreasing
in $p$. Under that theorem's hypotheses one may take $p=\pcert$.
Definition~5 and \S6.1 of \cite{full} sample
$\pi$ on all $K$ coordinates, whereas round~2 of
\cite[Fig.~3, p.~15]{full} specifies a permutation on $K-k$
coordinates, where $k$ is the number of rows of the public matrix.
Applying the bound to that compressed protocol requires a separate
argument relating the two sampling laws.

Carozza and Couteau \cite[Thm.~1, pp.~25--26]{threshold} also use a
combinatorial bound for threshold signatures. They refer to Lemma~7
and cite the conference paper \cite{conf}. The full version gives
the estimate \cite[Lem.~7, p.~19]{full}.

\section*{AI disclosure}
\noindent GPT-6.3 Astra provided the proof. The authors revised and formalized it.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}